\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[total={151mm,233mm},top=30mm,headheight=15pt,headsep=11pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{RGB}{19,70,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Mingon Kim},pdftitle={Counting nonreal zeros of reciprocal polynomials by a two-point estimate}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\authorinfo}{\par\bigskip\noindent\rule{\linewidth}{0.35pt}\par
\noindent\small\textsc{Mingon Kim}\quad Independent researcher, Busan, Republic of Korea\\
\href{mailto:nut40000000@gmail.com}{\texttt{nut40000000@gmail.com}}\qquad
\href{https://orcid.org/0009-0004-3573-9929}{ORCID 0009-0004-3573-9929}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\begin{minipage}{\linewidth}\centering Counting nonreal zeros of reciprocal polynomials by~a~two-point~estimate\end{minipage}\par}
\vspace{9pt}
{\large Mingon Kim}\par
\vspace{4pt}
{\small 13 December 2026}
\end{center}
\begin{abstract}
We bound the number of nonreal zeros of a reciprocal polynomial from
below by comparing its modulus at a real point and at a point directly
above it. A zero-free disk tangent to the real line limits the loss from
each nonreal zero. Multiplying the direct and reciprocal factors gives a
uniform gain from each real zero, regardless of its size. For powers of
binomial coefficients we deduce a conditional linear lower bound from
a uniform approximation on one fixed disk. The finite inequality and
the conditional implication are formalized in Lean 4.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} 30C15, 26C10, 68V20.}

\section{A finite count}
For a real zero $r$ the distance from $t+\ii h$ to $r$ exceeds the
distance from $t$ to $r$ whenever $t$ is real and $h>0$. For a distant
zero the ratio of the two distances can be arbitrarily close to one.
Reciprocity supplies a second factor whose growth compensates for
this loss of uniformity.

Let $P$ be monic of degree $n$ with complex coefficients and let
$r_1,\ldots,r_n$ list its zeros with multiplicity. We use reciprocity in
the following form, valid for every $z\in\C$,
\begin{equation}\label{pair}
 P(z)=\prod_{j=1}^n(z-r_j)=\prod_{j=1}^n(1-zr_j).
\end{equation}
Write $M=\#\{j:\operatorname{Im}r_j\ne0\}$. Here we count zeros off the
real line. A different question concerning reciprocal polynomials is to
count zeros on the unit circle under coefficient restrictions
\cite{Erd}.

\begin{theorem}\label{growth}
Let $-1\le t\le1$, $h>0$, $w=t+\ii h$ and $A=1+h^2/4$.
If $P$ has no zero in the open disk $|z-w|<h$, then
\begin{equation}\label{big}
 A^n |P(t)|^4\le (16A)^M |P(w)|^4 .
\end{equation}
If also $P(t)\ne0$ and $|P(w)|\le2|P(t)|$, then every nonnegative
integer $m$ with $A^m\ge16$ gives
\begin{equation}\label{bound}
 n\le (m+1)M+m.
\end{equation}
\end{theorem}
The first inequality allows a direct comparison even when the
factor $2$ in the second assertion is unsuitable.

\newpage
\begin{proof}
For a single zero $r$ put $W(z,r)=|z-r|^2|1-zr|^2$. By \eqref{pair},
\[
 \prod_{j=1}^n W(z,r_j)=|P(z)|^4 .
\]
For $r$ real we have
\[
 |w-r|^2=(t-r)^2+h^2,\qquad
 |1-wr|^2=(1-tr)^2+h^2r^2 .
\]
If $|r|\le1$, then $|t-r|\le2$, so the first squared modulus is
at least $A(t-r)^2$. If $|r|\ge1$, then $|1-tr|\le2|r|$, so the
second is at least $A(1-tr)^2$. The other factor never decreases.
Thus every real zero satisfies
\begin{equation}\label{real}
 W(w,r)\ge A W(t,r).
\end{equation}

For a nonreal zero $r$ the open disk excludes both $r$ and $1/r$,
by the two products in \eqref{pair}. Hence
\[
 |w-r|\ge h,\qquad |1-wr|\ge h|r|.
\]
The triangle inequality gives
$|t-r|\le 2|w-r|$ and $|1-tr|\le2|1-wr|$. Consequently
\begin{equation}\label{loss}
 W(w,r)\ge W(t,r)/16 .
\end{equation}
Multiplying \eqref{real} and \eqref{loss} over the two classes gives
\eqref{big}. Under the additional hypotheses we may cancel
$|P(t)|^4$ and obtain
\[
 A^n\le (16A)^M\,16\le A^{(m+1)M+m}.
\]
Since $A>1$, this proves \eqref{bound}.
\end{proof}

\begin{example}\label{circle}
Take $P(z)=1+z^n$ with $n\ge1$, $t=0$ and $h=1/2$. The two products
in \eqref{pair} coincide because $z^nP(1/z)=1+z^n$ for $z\ne0$,
and at zero both equal one. The disk $|z-\ii/2|<1/2$ lies in $|z|<1$,
where $|z^n|<1$. Moreover $|P(\ii/2)|\le 1+2^{-n}\le2|P(0)|$.
Taking $m=46$ works since $(17/16)^{46}\ge16$. This gives
\[
                         n\le47M+46.
\]
The point of the example is that the certificate uses a disk and two
values, without computing the zeros.
\end{example}

\newpage
\section{A criterion for powers of binomial coefficients}
For real $\gamma$, write
\[
 P_{n,\gamma}(z)=\sum_{k=0}^n\binom nk^{\!\gamma}z^k
\]
and let $M_n(\gamma)$ count its nonreal zeros with multiplicity.
Following the question of Jalowy, Kabluchko and Marynych
\cite[Remark~4.8]{JKM}, Kabluchko and Marynych
\cite[Theorem~1.1]{KM} proved that the zeros are simple and negative
for $\gamma\ge2$, and that $M_n(\gamma)\to\infty$ for fixed
$1<\gamma<2$. We give a sufficient condition for a linear lower bound.

\begin{corollary}\label{local}
Fix $\gamma\in\R$, $t\in[-1,1]$ and $h>0$, and set $w=t+\ii h$.
Suppose that for every sufficiently large $n$ some $c_n\in\C$ satisfies
\begin{equation}\label{flat}
 |c_n zP_{n,\gamma}(z)-1|\le\tfrac14
 \qquad (|z-w|\le h).
\end{equation}
Then there is an integer $K\ge1$ such that
$n\le K M_n(\gamma)$ for all sufficiently large $n$.
\end{corollary}
\begin{proof}
Put $P=P_{n,\gamma}$. The symmetry $\binom nk=\binom n{n-k}$
gives $z^nP(1/z)=P(z)$ for $z\ne0$. Since $P$ is monic with constant
term one, factoring gives \eqref{pair}, including at zero.
By \eqref{flat}, $P$ is nonzero throughout the closed disk. At its
point of tangency and its center we obtain
\[
 \tfrac34\le |c_n|\,|t|\,|P(t)|,\qquad
 |c_n|\,|w|\,|P(w)|\le\tfrac54 .
\]
As $|w|\ge |t|$, these imply $|P(w)|\le2|P(t)|$. Choose $m$ with
$(1+h^2/4)^m\ge16$, independently of $n$. Theorem~\ref{growth}
gives $n\le(m+1)M_n(\gamma)+m$. For $n\ge2m$ this yields the
claim with $K=2m+2$.
\end{proof}
Establishing \eqref{flat} for $1<\gamma<2$ remains a separate
analytic problem. The corollary makes no unconditional claim about
the rate of divergence in that range.

\paragraph{Formal verification.}
In \texttt{Reciprocal.lean}, \texttt{paired\_growth} and
\texttt{lower\_count} prove Theorem~\ref{growth}.
The declarations \texttt{circle\_example} and \texttt{count\_of\_sector}
prove Example~\ref{circle} and Corollary~\ref{local}, respectively,
using Lean and Mathlib 4.19.0.

\paragraph{Author contributions and AI use.}
Mingon Kim selected the research direction. OpenAI Codex developed the
proofs, wrote the manuscript and implemented the formal verification.

\authorinfo
\end{document}